\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}
\usepackage{booktabs}
\newcommand{\FC}{F_{\mathrm{cl}}}
\newcommand{\HH}{\mathcal H}
\allowdisplaybreaks[1]
\title[Finite pairings and harmonic sums]{Finite pairings for binomial cubes and harmonic sums at complex multiplication parameters}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Finite pairings for binomial cubes and harmonic sums at complex multiplication parameters},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
For primes inert in $\mathbb Q(\sqrt{-7})$, we obtain the third digits of
two truncated binomial cubes and a quartic multinomial sum.
We also find a nonzero residue modulo $p^2$ for a harmonic sum
conjectured to vanish by Z.-W. Sun. We reconstruct the
crystalline comparison in the cyclic basis and determine the
common unit using a septic Cartier calculation. Retaining the different divisibilities of the columns
under transport also gives the reciprocal-weight comparison between
bases $1$ and $4096$ modulo $p^3$. At four further regular inert parameters a finite pairing and its derivative determine both residues by polynomial identities. We relate these to the singular and ordinary values, including the ordinary harmonic derivatives.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
The central binomial cubes at bases $1$ and $4096$ have the same
split-prime evaluation after a quadratic twist. For inert primes,
Z.-H. Sun conjectured that the two nonzero third digits occur in the
ratio $352/9$ \cite[Conjecture 4.8]{SunD}. In another direction,
Z.-W. Sun \cite[Conjecture 54(iii)]{SunW} predicted a zero second
digit for an unweighted harmonic sum at base one. Both questions can
be read from a single row of a matrix of Frobenius.

The first three results draw from the digit estimates and
crystalline comparisons of \cite{Digit,Block}. Here we derive the comparison in the
regular locus and track the common unit on both sides of the
degree-two isogeny. For four other regular inert parameters we use a finite polynomial pairing and a Wronskian. They give a direct calculation of the third digit and the harmonic derivative without that crystalline input. The split calculations have a
different role. They supply the ordinary values directly and permit
an application to the reciprocal weights of
\cite[Conjectures 5.20--5.22]{SunA}. For the inert calculation the
remaining scalar is evaluated by a septic quotient
\cite[pp.~127--128]{Periods}. The point of our argument is that the
transport error in one column is smaller than its entrywise bound
would suggest. A second column controls the harmonic sum.

\subsection{Main results}
For an odd prime $p$ put $h=(p-1)/2$, $e=(-1)^h$, $B_k=\binom{2k}k$
and $H_j=\sum_{i=1}^j1/i$, with $H_0=0$. Write
\[
 s_k(1)=B_k^3,\quad s_k(4096)=eB_k^3/4096^k,\quad
 s_k(81)=\frac{(4k)!}{(k!)^4\,81^k},\qquad
 S_b=\sum_{k=0}^{p-1}s_k(b).
\]
For $p=7m+r$ with $r\in\{3,5,6\}$ define
\[
 L=c_r\binom{3m}m,\qquad (c_3,c_5,c_6)=(-2,8/3,-44/5).
\]
This is a $p$-adic unit since $3m<p$ and the prime $11$ lies
in the split class $4\bmod 7$.
We write $\vp(p)=1$. Congruences of rational numbers are read after
cancellation.

\begin{introtheorem}[Inert values]\label{A}
For each prime $p>3$ with $p\bmod7\in\{3,5,6\}$,
\[
 (S_1,S_{4096},S_{81})
 \equiv\frac{p^2}{L^2}\left(-11,-\frac{9}{32},-\frac{50}9\right)
 \pmod{p^3}.
\]
\end{introtheorem}
The proof in \S\ref{sec:inert} also identifies Sun's alternative
binomials. With the split evaluation of Sun and Ye
\cite[Theorem 1.1]{SY} this gives both parts of
\cite[Conjecture 4.8]{SunD}.

\begin{introtheorem}[Harmonic correction]\label{B}
For each prime $p>3$ with $p\bmod7\in\{3,5,6\}$, one has
\[
 \HH_p=\sum_{k=0}^h B_k^3(H_{2k}-H_k)
 \equiv -\frac{49p}{6L^2}\pmod{p^2},\qquad \vp(\HH_p)=1.
\]
\end{introtheorem}
Thus the zero residue in \cite[Conjecture 54(iii)]{SunW}
fails at every prime under consideration. See \S\ref{sec:harmonic}.

For the reciprocal comparison set
\[
 V_{b,j}=\sum_{k=0}^{p-1}\frac{s_k(b)}{(2k-1)^j}.
\]
We use $1\le j\le3$ at the cube bases and $j=1$ at $81$.

\begin{introcorollary}[Comparison of reciprocal sums]\label{C}
For each odd prime $p$ with $p\bmod7\in\{3,5,6\}$,
\[
 V_{1,1}+64 V_{4096,1}\equiv0\pmod{p^3}.
\]
\end{introcorollary}
This is the last comparison in \cite[Conjecture 5.21]{SunA}.
Its proof in \S\ref{sec:V} retains a common unknown unit through
three digits. In \S\ref{sec:other} we evaluate the remaining
weights, distinguishing the journal statements from the earlier
version \cite[Conjectures 2.20--2.22]{SunC}. Antecedents include
the reciprocal formulas of Z.-H. Sun
\cite[Theorems 2.3 and 5.3]{Sun22}. In particular the inert
first reciprocal sums at $4096$ and $81$ are already Corollary C of
\cite{Block}. We make no assertion of chronological priority. For earlier split formulas at $1,4096$ including the first two inverse odd weights, see \cite[Theorem~3.1]{S26}. At $81$ the split linear weight and the first reciprocal sum through $p-2$ are in \cite[Theorem~6.1 and Remark~6.1]{S26}. The upper limits matter at the third digit.

\subsection{Other bases and the harmonic problem}
For any $p$-unit $b$ set
\[
 P_b=\sum_{k=0}^h B_k^3 b^{-k},\qquad
 A_b=\sum_{k=0}^h B_k^3 b^{-k}(H_{2k}-H_k),\qquad t=\left(\frac2p\right).
\]
Use $E(X)=4X^2-2p-p^2/(4X^2)$ when $p\nmid X$.
\begin{introtheorem}[Four regular bases and the singular value]\label{D}
Let $p>3$ be prime. If $p\equiv1\bmod3$ write $p=x^2+3y^2$, and for $p\equiv1\bmod4$ write $p=u^2+v^2$ with $u$ odd. Define
$B=\binom h{\lfloor p/6\rfloor}$ and $C=\binom{h-1}{\lfloor p/4\rfloor}$.
Then modulo $p^3$,
\[
\begin{aligned}
 (P_{16},eP_{256})&\equiv
 \begin{cases}(1,1) E(x)& p\equiv1\bmod3,\\
 (-1,1/8)p^2/B^2& p\equiv2\bmod3,\end{cases}\\
 (P_{-8},P_{64},tP_{-512})&\equiv
 \begin{cases}(1,1,1)E(u)&p\equiv1\bmod4,\\
 (3/4,-1/4,1/8)p^2/C^2&p\equiv3\bmod4.
 \end{cases}
\end{aligned}
\]
The second triple holds also at $p=3$.
\end{introtheorem}
These are \cite[Conjectures~4.9--4.10]{SunD}. Terms beyond $h$ contribute zero modulo $p^3$ and $t=(-1)^{(p-1)/4}$ or $(-1)^{(p+1)/4}$ in the respective classes. Section~\ref{finiteIV} gives a finite argument independent of the marked comparison. Sun \cite[Theorem~3.5(i)]{S26} already gives the inert value at $-8$.

\begin{introcorollary}[Harmonic comparisons]\label{E}
For each odd prime $p$, one has modulo $p^2$
\[
\begin{array}{ll}
 2A_{-8}\equiv A_{64},\quad 3A_{64}\equiv2tA_{-512}
        &p\equiv1\bmod4,\\
 2A_{-8}\equiv-7A_{64},\quad A_{64}\equiv-tA_{-512}
        &p\equiv3\bmod4,\\
 2A_{16}\equiv e A_{256}&p\equiv1\bmod3,\\
 A_{256}\equiv0&p\equiv2\bmod3 .
\end{array}
\]
\end{introcorollary}
These are parts (i) and (ii) of \cite[Conjecture~54]{SunW}. See \S\S\ref{finiteIV}--\ref{splitIV}. The Wronskian determines a sign lost in squaring the Hasse polynomial.

\section{Proof strategy and dependencies}
The first column computes moments. The entry in the next column
is a derivative in the offset variable, taken at the origin.
At an inert prime the two columns depend on the same unit
$\vartheta$. Its reduction is needed for Theorems \ref{A} and
\ref{B}. It cancels from Corollary \ref{C}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
every node/.style={align=center,font=\small,inner sep=4pt},
inbox/.style={draw,thin,rounded corners=2pt,text width=3.7cm},
outside/.style={inbox,dashed,draw=citeblue},
main/.style={inbox,thick,fill=black!6}]
\node[inbox] (t) at (-4.8,0) {Digit estimates\\\S\ref{sec:transport}};
\node[inbox] (m) at (0,0) {Marked rows\\\eqref{marked}};
\node[inbox] (s) at (4.8,0) {Septic derivative\\\S\ref{sec:inert}};
\node[inbox] (col) at (-4.8,-1.9) {Column lemma\\Lemma \ref{lemma:col}};
\node[inbox] (mom) at (0,-1.9) {Moments\\Lemma \ref{lemma:row}};
\node[inbox] (sep) at (4.8,-1.9) {Unit residue\\Lemma \ref{lemma:septic}};
\node[inbox] (rec) at (-4.8,-3.8) {Reciprocal identities\\Lemma \ref{lemma:rec}};
\node[main] (a) at (0,-3.8) {Theorem \ref{A}\\Third digits};
\node[main] (b) at (4.8,-3.8) {Theorem \ref{B}\\Harmonic sum};
\node[main] (c) at (-4.8,-5.7) {Corollary \ref{C}\\Comparison};
\node[outside] (g) at (4.8,-5.7) {Split periods\\\cite{SY}};
\node[inbox] (d) at (0,-5.7) {Reciprocal tables\\\S\ref{sec:other}};
\foreach \x/\y in {t/col,col/mom,m/mom,s/sep,rec/c,rec/d,g/d}
 \draw[->] (\x) -- (\y);
\coordinate (join) at (2.4,-2.85);
\draw (mom.south east) -- (join) -- (sep.south west);
\fill (join) circle (1.5pt);
\draw[->] (join) -- (a.north east);
\draw[->] (join) -- (b.north west);
\draw[->] (mom.south west) -- (rec.north east);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external evaluations. The comparison in
\S\ref{sec:transport} uses smooth proper direct images and
uniqueness of overconvergent intertwiners \cite{etesse84,ked84}.
We derive the mixed row and both exchanged coefficients before
using the reciprocal identities.

\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},b/.style={draw,rounded corners=2pt,text width=38mm,inner sep=4pt},e/.style={b,dashed,draw=citeblue},m/.style={b,thick,fill=black!6},arr/.style={-{Stealth[length=2mm]}}]
\node[b] (q) at (-4.8,0) {Polynomial pairing\\Lemma~\ref{gramIV}};
\node[b] (w) at (0,0) {Wronskian\\Lemma~\ref{wIV}};
\node[e] (k) at (4.8,0) {Linear moments\\\cite{GZ,Long,Swisher}};
\node[b] (h) at (0,-1.6) {Inert table\\\S\ref{finiteIV}};
\node[e] (l) at (-4.8,-1.6) {Prior evaluations\\\cite{SY,LR,Beukers}};
\node[m] (d) at (-4.8,-3.2) {Theorem~\ref{D}\\Five periods};
\node[b] (f) at (4.8,-1.6) {Split comparison\\\S\ref{sec:transport}};
\node[b] (g) at (4.8,-3.2) {Split derivatives\\\S\ref{splitIV}};
\node[e] (r) at (-4.8,-4.8) {Harmonic values\\\cite{Tauraso,Mao}};
\node[m] (a) at (0,-4.8) {Corollary~\ref{E}\\Comparisons};
\foreach \x/\y in {q/h,w/h,k/h,h/d,l/d,f/g,d/a,g/a,r/a,h/a}\draw[arr](\x)--(\y);
\end{tikzpicture}
\end{center}
The second diagram separates the inert calculation from the split harmonic comparison. The split derivatives also use the untwisted column argument of \S\ref{sec:transport}.

\section{Transport and the marked rows}
\label{sec:transport}
We use the three sets of parameters
\[
\begin{array}{c|ccccc}
 b&d&N&\psi&\ell&a\\\hline
 1&2&64&1&-4/21&1/882\\
 4096&2&64&e&-5/84&1/882\\
 81&4&256&1&-4/35&9/4900
\end{array}
\]
Put $w=1/b$, $z=Nw$, $c=(d-1)/d^2$, and $g_k=s_k(b)b^k/\psi$.
Throughout this section $p>7$. Both $w$ and $1-z$ are units, since
$1-z$ is one of $-63,63/64,-175/81$.

\subsection{Digit transfer}
The interpolants in \cite[\S\S2--4]{Digit} are restricted power
series $\Phi_r$ over $\Zp$ with $\Phi_r(n)=g_{pn+r}/g_n$ for
$n\ge0$, $0\le r<p$. For $j=0,1,2$ write
\[
 D_j(x)=\sum_{r=0}^{p-1}w^r\Phi_r(x)(px+r)^j .
\]
We verify the following properties,
also used in \cite[\S2, (F1)--(F5)]{Block}. Coefficients of $x^i$ in $D_j$
belong to $p^{\min(i,3)}\Zp$. Row $j$ of $F(w)$, indexed from zero,
is the image of $D_j$ under an integral linear remainder map
fixing the coefficient rows of polynomials of degree at most two.
Closed Frobenius is $\FC=F(w)P(w^p,w)$, where $P(t,w)$ solves
\[
 t\frac{\partial P}{\partial t}=A(Nt)P,\quad P(w,w)=I,\qquad
 A(z)=\begin{pmatrix}0&1&0\\0&0&1\\
 \frac{cz}{2(1-z)} & \frac{(1/2+c)z}{1-z}&\frac{3z}{2(1-z)}
 \end{pmatrix}.
\]
\subsection*{The analytic matrix and the geometric map}
We verify the comparison in our normalization, following
\cite[\S\S2, 4, 6]{Digit}. In this subsection $p>7$.
Allow $w$ to vary, with $z=Nw$ and $d=2,4$.
Use $H(X)=(X+1/2)(X+1/d)(X+1-1/d)$ and
$g_k=\prod_i(ik)!^{b_i}$, where $(b_1,b_2,b_3,b_4)$ is $(-6,3,0,0)$ or $(-4,0,0,1)$ respectively.
Thus $\sum i b_i=0$, only $b_1$ is negative, and
$(k+1)^3g_{k+1}=N H(k)g_k$.

\smallskip\noindent\emph{Digit estimates.}
Write $L_s(X)$ for the polynomial with values
$\sum_{j=0}^{n-1}j^s$ at $X=n$ and $h_s=\sum_{a=1}^{p-1}a^{-s}$.
For $0\le r<p$ put
\begin{align*}
 \Lambda(X)&=\sum_i b_i\sum_{s\ge1}
    \frac{(-1)^{s-1}p^s h_s}{s} L_s(iX),\\
 \Phi_r(X)&=\exp(\Lambda(X))g_r
    \prod_i\prod_{a=1}^{ir}(1+ipX/a)^{b_i}.
\end{align*}
For every integer $n\ge0$ these formulas give
$\Phi_r(n)=g_{pn+r}/g_n$. Indeed, removing multiples of $p$ from the
complete blocks leaves products of $1+pj/a$ for $1\le a<p$,
$0\le j<in$. The factorial and $p$-power constants cancel by balance.
Taking logarithms gives $\Lambda$. The last $ir$ terms then give
the finite products. In particular $\Phi_r(0)=g_r$ and
$\Phi_0'(0)=0$, the latter by balance in each linear coefficient.

The expansion of $j^s$ in falling factorials has integral coefficients.
Summing the term of order $i$ gives the falling factorial of order
$i+1$ divided by $i+1$. Thus the valuation of each coefficient in
the $s$-summand is at least
$s-v_p(s)-\lfloor\log_p(s+1)\rfloor+v_p(h_s)$.
Here $h_2\equiv0\bmod p$ by summing powers in the residue field
and $2h_1\equiv-ph_2\bmod p^2$ by reflection. The bound is at
least $3$ and at least $2(s+1)/3$ for every $s\ge1$. For $3\le s<10$
this is immediate. For $s\ge10$ use
$2\log_{11}(s+1)\le(s-2)/3$.
The degree is at most $s+1$ and the constant vanishes.
In degree $j>0$ only powers $\Lambda^n$ with $n\le j$ enter the exponential.
Division by $n!$ costs at most $n/(p-1)$ digits, so each coefficient
of positive degree $j$ in the exponential has valuation at least
$\max(3,j/2)$. The factors with $p\mid a$ occur only with positive
exponents. Their product is integral of degree $v_p(g_r)$ since
$ir<p^2$. The other factors contribute valuation at least their
degree. Hence
\[
 v_p([X^j]\Phi_r)\ \ge\ \max\{\min(j,3),j/2\}.
\]
This bound also holds after multiplication by $(pX+r)^a$ for
any integer $a\ge0$.

\smallskip\noindent\emph{Remainders and horizontality.}
On polynomial weights put
\[
 K_w f=X^3f(X)-NwH(X)f(X+1),\qquad
 T_w f=\sum_{r=0}^{p-1}w^r\Phi_r(X)f(pX+r).
\]
Subtracting multiples of $K_w X^j$ in descending order leaves a
unique quadratic remainder $R_w f$ with row coordinates in
$1,X,X^2$. The pivot is $1-Nw$, so for a unit pivot this reduction
is bounded on the Gauss norm and extends to restricted power series.
The consecutive coefficient recurrence gives
\[
 T_wK_w f=p^3K_{w^p}\big(\Phi_0(X) f(pX)\big).
\]
Indeed consecutive digits cancel, leaving the terms at $0,p$.
At $X=n$ the last term uses
$g_{p(n+1)}/g_n=\Phi_0(n+1)N H(n)/(n+1)^3$.
The equality on integers suffices by the identity theorem for power series.
Consequently the matrix $F(w)$ with rows $R_{w^p}T_w X^j$,
$j=0,1,2$, intertwines the remainders.

Write $\theta=w\,d/dw$ and let $A(z)$ denote the companion matrix
displayed above.
The operator $\theta+X$ commutes with $K_w$ and acts on a remainder
row $v$ by $\theta v+vA(Nw)$. Also
$(\theta+pX)T_w=T_w(\theta+X)$ by differentiating each summand.
Thus
\[
 \theta F=A(Nw)F-pFA(Nw^p).
\]
For the analytic justification, $r_j(s)=R_s X^j$ satisfies
$r_{j+1}=\theta_s r_j+r_j A(Ns)$ with $r_0=(1,0,0)$. Its denominator
can be taken to be $(1-Ns)^j$ with integral numerator of degree
at most $j$. On $|w|_p\le p^\epsilon$, $|1-Nw|_p\ge p^{-\epsilon}$
with $0<4p\epsilon<1$, one has $|1-Nw^p|_p=|1-Nw|_p^p$ by
subtracting $(1-Nw)^p$ and bounding the difference by
$p^{-1+p\epsilon}$. Thus $\|r_j(w^p)\|\le p^{2p\epsilon j}$.
The $j$th summand of each reduced digit series has norm at most
$p^{(p-1)\epsilon+(2p\epsilon-1/2)j}$.
It follows that the matrix is analytic on this strict neighborhood,
with termwise differentiation on smaller ones.
At zero $F$ is triangular with diagonal $1,p,p^2$.
Taking traces in the differential equation near zero and continuing
on the connected rational domain gives
\[
 (\det F(w))^2=p^6\left(\frac{1-Nw^p}{1-Nw}\right)^3,
\]
since $\operatorname{tr}A(z)=3z/(2(1-z))$. In particular the inverse
is overconvergent too.

\smallskip\noindent\emph{One scalar on the entire parameter line.}
Write $4t(1-t)=Nw$ and $\eta=dx/y$ on the indicated curve.
Here $y^2=x(x-1)(x-t)$ for $d=2$, and $y^2=x(x^2+x+t/4)$ for $d=4$.
In the cyclic basis $e_j=\nabla_\theta^j\eta^2$ the connection
matrix is $A(z)$. Here is a direct check. With $y^2=f(x,t)$ and
$\mathcal G=t(1-t)\partial_t^2+(1-2t)\partial_t-(d-1)/d^2$,
the identity
\[
 \mathcal G\eta=\tfrac12\,d_x(B/y^3)
\]
holds at fixed $x$, with
 $B=x^2(x-1)^2$ for signature two and $16B=(t+4)x^2+16x^3+12x^4$ for signature four.
Indeed multiplication by $4f^{5/2}$ reduces the check to
$t(1-t)(3f_t^2-2ff_{tt})-2(1-2t)ff_t-4(d-1)f^2/d^2
=2f B_x-3B f_x$. This equality of second-kind differentials gives
the cohomological equation. The two rank-two exponents at $0,1$
are $0,0$ and those at infinity are $1/d,1-1/d$.
The Wronskian is a nonzero constant divided by $t(1-t)$,
so the local monodromies at zero and one are nontrivial unipotents.
Their invariant lines differ since the monodromy at infinity has
no eigenvalue one. Their Zariski closure contains both opposite
unipotent groups and hence $\mathrm{SL}_2$. The Gauss module
and its symmetric square are therefore absolutely irreducible.
This argument descends to the rational differential modules over
$\mathbb Q_p(t)$ since a rational invariant subspace, given by finitely
many coefficients, would give one over $\mathbb C$ by embedding
the field generated by these coefficients. Thus the map sending
the cyclic generator of the Gauss module to the nonzero class
$\eta$ is an isomorphism. It is generically so by irreducibility,
and a horizontal map of equal ranks has locally constant rank at
ordinary points by its determinant equation.
In $z$ coordinates $\nabla_\theta^2\eta=G_1\nabla_\theta\eta+G_0\eta$
with $G_1=z/(2(1-z))$, $G_0=(d-1)z/(4d^2(1-z))$.
The product rule now gives the stated cyclic matrix, with basis
change triangular of diagonal $1,2,2$ from the monomials in
$\eta,\nabla_\theta\eta$.

Remove $0,1,1/2,\infty$ from the $t$-line. The projective Weierstrass
cubics lift as smooth proper hypersurfaces over this base since their
discriminants are units there. The relative rigid cohomology with
its Frobenius is overconvergent by the smooth projective direct image
and base change theorem \cite[Theorem~3.1, (3.1.1)--(3.1.2)]{etesse84}.
In its lifted de Rham realization the connection is Gauss--Manin.
In particular on each good residue disc Taylor transport supplies
a full horizontal basis. Lift $w\mapsto w^p$ by the branch
\[
 1-2t^\sharp=(1-2t)^p
 \sqrt{(1-Nw^p)/(1-Nw)^p},
\]
taking the root congruent to $1$. The estimate above ensures
overconvergence and $t^\sharp\equiv t^p\bmod p$.
If $\Xi$ sends rows from $t^\sharp$ to $t$ by the symmetric square
of crystalline pullback, horizontality gives
$\theta\Xi=pA(Nw^p)\Xi-\Xi A(Nw)$. Hence $\Xi^{-1}$ and $F$
obey the same equation. The punctures are distinct modulo $p$.
At the punctures the system is regular singular with $p$-integral
rational exponents, since symmetric squares take pairwise sums,
the cyclic basis adds only integral shifts, and $1/2$ was ordinary
before changing basis. Together with irreducibility and disc
triviality these verify all hypotheses of
\cite[Lemma~2.3.6 and Remark~2.3.7]{ked84}, using the Taylor
isomorphism to change Frobenius lift. We obtain
$F(w)=c_p\Xi^{-1}$ with a single $c_p\in\mathbb Q_p^\times$
before passing to any unramified extension.

For a regular unramified point with arithmetic Frobenius $\sigma$,
put $w^\sigma=4t^\sigma(1-t^\sigma)/N$.
The analytic transport $P(s,u)$ satisfies
$\theta_sP=A(Ns)P$, $P(u,u)=I$.
The cocycle rule changes the target from $t^\sharp$ to
$t^\sigma$, since these points agree modulo $p$ and the map to $w$
is \'etale there. Consequently
\[
 F(w)P(w^p,w^\sigma)=c_p(\operatorname{Sym}^2\Phi)^{-1},
\]
where $\Phi$ is the linearized crystalline map from $t^\sigma$ to
$t$. The logarithmic derivative of $\det P$ is $\operatorname{tr}A$,
so $(\det P(s,u))^2=((1-Nu)/(1-Ns))^3$.
At any regular $t\in\mathbb Z_p$ the determinant squared on the
left is therefore $p^6$. On the right it is $c_p^6/p^6$, since
the elliptic Frobenius has determinant $p$. This proves
$c_p^6=p^{12}$ without choosing a stationary lift.

Only one column is required to a higher precision.

\begin{lemma}[Column estimate]\label{lemma:col}
For $0\le j\le 2$ one has
\[
 \psi(\FC)_{j0}\equiv \sum_{k=0}^{p-1}k^j s_k(b)\pmod{p^3}.
\]
Here $0^0=1$. If $b=1$ then also
$(\FC)_{01}\equiv [x]D_0(x)\pmod{p^3}$.
\end{lemma}
\begin{proof}
The coefficient bound and the integral remainder show that the
$j$th row of $F(w)$ is the ordinary quadratic coefficient row of
$D_j$ modulo $p^3$. Its constant component is the desired raw
moment. Its linear and quadratic components lie in $p\Zp$ and
$p^2\Zp$, respectively. For $b=1$ the transport is the identity,
proving the last claim.

Write $(y,ty',(t\,d/dt)^2y)^t$ for column zero of $P(t,w)$.
At $t=w$ we have $y=1$, $y'=y''=0$.
All ordinary derivatives of this column at $w$ are integral by
successive differentiation of the system, since $1/t$ and
$1/(1-Nt)$ have integral Taylor expansions there. For $i\ge3$,
$\vp((w^p-w)^i/i!)\ge i-(i-1)/(p-1)>2$.
Thus at $t=w^p$ the column is
$(1+O(p^3),O(p^2),O(p))^t$.
The product with the row above preserves its first component
modulo $p^3$. This adapts \cite[\S12.3, (M3)]{Periods} from signature three
to signatures two and four, sharpening \cite[Lemma 6.1]{Block}.
\end{proof}

\smallskip\noindent\emph{Normalization of the scalar.}
For $t\in\mathbb Z_p$ regular, let $a_p$ denote the elliptic trace.
All but the first column of $\FC$ vanish modulo $p$, since $P$ is
the identity modulo $p$. The first entry of the first column is
$\sum_{k<p}g_kw^k\bmod p$. We compute this sum modulo $p$ without
a Frobenius comparison. With $h=(p-1)/2$, set $A_d(t)=[x^{p-1}]f^h$.
Expanding the cubic gives
\[
 A_2(t)=(-1)^h\sum_{j\le h}\binom hj^2t^j,\qquad
 A_4(t)=\sum_{2j\le h}\binom h{2j}\binom{2j}j(t/4)^j.
\]
All sums here start at zero. Reduction of $h$ to $-1/2$ shows that
up to the displayed sign these polynomials are the truncations of
$\sum_{j\ge0}(1/d)_j(1-1/d)_j t^j/(j!)^2$ through $j=p-1$
modulo $p$, using rising factorials. The infinite series satisfies
$\mathcal G y=0$ by the coefficient ratio, so its square in $z$
satisfies the cyclic equation $\theta^3 u=zH(\theta)u$ and equals
$\sum_{k\ge0}g_k(z/N)^k$ by the constant term. Coefficients below
degree $p$ in $t$ agree after truncation, and the two polynomials
modulo $p$ have degree less than $p$, since $g_k\equiv0$ for
$k>h$, $k<p$. Thus
\[
 \sum_{k<p}g_k(4t(1-t)/N)^k\equiv A_d(t)^2\pmod p.
\]
Summing $f(x,t)^h$ over the residue field gives $a_p\equiv A_d(t)$.
The trace of $c_p(\operatorname{Sym}^2\Phi)^{-1}$ equals
$(c_p/p^2)(a_p^2-p)$. Choose a regular rational residue with
$A_d(t)\ne0$, possible because $A_d$ has nonzero constant term and
degree at most $h<p-3$. The trace identity implies
$c_p/p^2\equiv1\bmod p$. This is a sixth root of unity, so $c_p=p^2$
by simple-root lifting. This value applies also when the two sheets
are exchanged. In particular for rational regular $w$ we have
\[
 \FC=p^2(\operatorname{Sym}^2\Phi)^{-1}.
\]

\subsection{Marked action at discriminant seven}
Write
\[
 K_b=\sum_{k<p} k s_k(b),\quad T_b=\sum_{k<p} k^2s_k(b),\quad
 G_0=\frac{cz}{4(1-z)},\quad G_1=\frac{z}{2(1-z)}.
\]
A sum over $k<p$ begins at zero. We derive the marked rows of
\cite[Lemmas 3.2--3.4 and 4.1--4.3]{Block} and keep track of the
twist at the conjugate endpoint.

On a short model $Y^2=\xi^3+P\xi+Q$ obtained by translating the
abscissa, put $\eta=d\xi/Y$. Write
$\nabla_\theta\eta=(u+v\xi)\eta$ in cohomology. Direct reduction gives
\[
 \begin{array}{c|cc}
 d&u&v\\\hline
 2&-1/6&1/(2(2t-1))\\
 4&(3t-2)/(12(1-2t))&1/(2(1-2t))
 \end{array}
\]
Indeed differentiating the short equation and subtracting the
exact differential with primitive
$(-2v\xi^2+2u\xi-4Pv/3)/Y$ gives
$4Pu-6Qv=-\theta P$ and $6Qu+4P^2v/3=-\theta Q$.
The coefficients $P,Q$ in signatures two and four are respectively
\[
 \left(-\frac{t^2-t+1}{3},-\frac{(2t-1)(t^2-t-2)}{27}\right),
 \quad \left(\frac t4-\frac13,\frac2{27}-\frac t{12}\right),
\]
which give the table by substitution.

For a root $\xi_0$ of the short cubic put $D=3\xi_0^2+P$.
The degree-two quotient has
\[
 \widehat\xi=\xi+\frac{D}{\xi-\xi_0},\quad
 \widehat Y=Y\left(1-\frac{D}{(\xi-\xi_0)^2}\right),\quad
 (\widehat P,\widehat Q)=(-4P-15\xi_0^2,22Q+14P\xi_0).
\]
Substitution proves the equation. The map fixes infinity and has
kernel generated by $(\xi_0,0)$, hence is the indicated isogeny.
It pulls $\widehat\eta,\widehat\xi\widehat\eta$ back to
$\eta,(2\xi-\xi_0)\eta$ in cohomology. For the second equality subtract
$2d(Y/(\xi-\xi_0))=(\xi-\xi_0-D/(\xi-\xi_0))\eta$
from $(2\xi-\xi_0)\eta$.

If $Q^2/P^3=-28/125$, put $k=5Q/(14P)$ and
$\rho^2-\rho+2=0$. Then $\xi_0=(\rho-4)k$ is a root, and
$(\widehat P,\widehat Q)=(\rho^4P,\rho^6Q)$, using
$\rho^2=\rho-2$. Dividing the quotient coordinates by $\rho^2,\rho^3$
therefore gives a self-isogeny with eigenvectors
\[
 \eta_1=\eta,\quad \eta_2=(\xi+k)\eta/k,\qquad
 \text{eigenvalues }\rho,\ 1-\rho .
\]
Indeed the second pullback has numerator
$2\xi-\xi_0+\rho^2 k=2(\xi+k)$ and $2/\rho=1-\rho$.
For any two such models with $P,Q$ units, the coordinate scaling
identifying them acts by a common multiple on the two marked
vectors. This follows because $k$ scales as the abscissa.
All scalings are available over unramified extensions, since
the scale has unit twelfth power and $p>7$.

Put $s^2=-7$, $q^2=7$. The fibres and their marking data are
\[
\begin{array}{c|c|c|c|c|c}
 b&t&P&Q&k&m=v k\\\hline
 1&(1+3s)/2&5&2s&s/7&1/42\\
 81&(9+5s)/18&5(s-3)/72&(7-5s)/216&(s-7)/84&-3(1+s)/280\\
 4096&(8+3q)/16&-85/256&57q/2048&-9q/112&-3/28
\end{array}
\]
The first two give $Q^2/P^3=-28/125$. For $4096$ the entry $k$
is defined by transport. In fact $\xi_0=q/8$ gives quotient
$(\widehat P,\widehat Q)=(-5/16,q/32)$ with the required ratio
and $\widehat k=-q/28$. The pullbacks of the marked vectors are
$\eta_1,(9/2)\eta_2$ by the preceding formulas. Composing the
quotient, the self-isogeny and the dual quotient yields eigenvalues
$2\rho,2(1-\rho)$. In all rows
$\nabla_\theta\eta_1=\ell\eta_1+m\eta_2$ with $\ell=u-vk$ as in
the first table. Each $m$ is a unit. For $81$ use
$(1+s)(1-s)=8$.

Set
\[
 E=(1,0,0),\qquad M=(-2\ell,1,0),\qquad
 J=(2\ell^2-2G_0,-(2\ell+G_1),1).
\]
By the product rule they represent $\eta_1^2,2m\eta_1\eta_2,
2m^2\eta_2^2$ respectively. The pairing of $\eta,\xi\eta$ is a
universal nonzero constant by the residue at infinity, since in
the parameter $s_0=-\xi/Y$ their leading terms are $2\,ds_0$ and
$2s_0^{-2}\,ds_0$. Thus the pairing of
$\eta,\nabla_\theta\eta-\ell\eta$ is proportional to $1/(2t-1)$.
Writing $R_t=(2t^\sigma-1)/(2t-1)$, the determinant of $\Phi$
in this last pair of bases is $p/R_t$ by cup product compatibility.
Here $R_t=\left(\frac{1-z}p\right)$ because $z$ is rational.

Let $\chi=\left(\frac{-7}p\right)$. Relative Frobenius intertwines
each endomorphism with its Frobenius conjugate by functoriality
and good reduction. Thus $\Phi$ preserves the two marked lines if
$\chi=1$ and exchanges them if $\chi=-1$, since their distinct
eigenvalues are fixed or interchanged. The product of its two
nonzero entries is $\chi p/R_t$. Consequently
$M\FC=\chi pR_t M$. In the order $1,4096,81$ the values of $R_t$
are $\chi,e\chi,\chi$. This proves $M\psi\FC=pM$ in both cases.

Assume now $\chi=-1$. Write
$\Phi(\eta_1^\sigma)=c_1\eta_2$,
$\Phi(\eta_2^\sigma)=c_2\eta_1$ and
$\Theta_b=p c_2/c_1$.
An isogeny pulling the target classes back by multipliers
$a_1,a_2$ gives
$\Theta_{\rm source}=\Theta_{\rm target}
a_1a_1^\sigma/(a_2a_2^\sigma)$ by applying functoriality to both
classes. Thus $\Theta_1=\Theta_{81}=\vartheta$ and
$\Theta_{4096}=4\vartheta/81$. Since
$\psi p^2 m/(c_1 c_2m^\sigma)=p$ by the mixed row,
the coefficient of $E$ in $J\psi\FC$ is
$2m^2\psi p^2/c_1^2=2mm^\sigma\Theta_b=a\vartheta$.
The two exchanged coefficients have product $p^2$ by the same
mixed identity. With $U=a\vartheta$ we have proved
\begin{equation}\label{marked}
 E\psi\FC=\frac{p^2}U J,\qquad M\psi\FC=pM,\qquad J\psi\FC=UE .
\end{equation}
In particular the same $U$ occurs at both cube bases.
The rationality of the rows gives $\vartheta\in\mathbb Q_p$.
In fact $U$ is integral by the last identity and is a unit by
the first. Indeed the last column of $F(w)$ lies in $p^2\Zp^3$,
and it stays there under transport because the last column of
$P(w^p,w)$ is $(O(p^2),O(p),1+O(p))^t$ by the initial differential
equation. Its product with the first row in \eqref{marked} shows
$p^2/U\in p^2\Zp$. Since $a$ is a unit, so is $\vartheta$.

\begin{lemma}[Moment formulas]\label{lemma:row}
Under \eqref{marked}, modulo $p^3$ one has
\begin{align}
 S_b&\equiv 2p^2(\ell^2-G_0)/U,\label{S}\\
 K_b&\equiv 2\ell(S_b-p),\label{K}\\
 T_b&\equiv (2\ell^2+2G_1\ell+2G_0)S_b-(4\ell^2+2G_1\ell)p+U.
 \label{T}
\end{align}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lemma:col} to the first components in
\eqref{marked}. The first two give \eqref{S} and \eqref{K}.
The third gives $(2\ell^2-2G_0)S_b-(2\ell+G_1)K_b+T_b\equiv U$.
Inserting \eqref{K} gives \eqref{T}.
\end{proof}

\section{The septic unit and the inert periods}\label{sec:inert}
We first recover \cite[(2.4)]{Block} directly from the moment rows.
Set $R=\sum_{k=0}^h B_k^3/(k+1)$. At $b=1$ the elementary
identity \eqref{Ceq} proved below gives
$R\equiv2S_1+4K_1+63T_1/8\bmod p^2$. Its proof uses only the
coefficient ratio. Inserting \eqref{S}--\eqref{T} gives
\begin{equation}\label{R}
 \vartheta\equiv112R+128p\pmod{p^2}.
\end{equation}
The following reduction needs no closed expression for $R$ to
two digits.

\begin{lemma}[Septic residue]\label{lemma:septic}
For each inert prime $p>7$,
\[
 R\equiv -L^2/7,\qquad \vartheta\equiv-16L^2\pmod p.
\]
\end{lemma}
\begin{proof}
Let $t_0=64/63$, $Z=4t(1-t)$ and put
\[
 A_4(t)=\sum_{k<p}B_k\binom{4k}{2k}(t/64)^k,\qquad
 P_4(Z)=\sum_{k<p}\frac{(4k)!}{(k!)^4}(Z/256)^k.
\]
At $p\ne13$ the point $Z_0=-256/3969$ is regular.
We detail the Cartier calculation of
\cite[(14.9)--(14.12) and Proposition~15.8]{Periods}.
Over the residue field let $f=x(x^2+x+t/4)$,
$A=[x^{p-1}]f^h$ and $B=[x^{p-2}]f^h$. Thus $A=A_4\bmod p$
by the preceding expansion. We have
$t(1-t)A'=tA/4+B/2$: multiply
\[
 -t(1-t)f_t/2=(t/4+x/2)f+D_xf-Df_x/2,\qquad
 D=(t/2-1)x-x^2
\]
by $f^{h-1}$ and extract degree $p-1$. The last two terms
give $(Df^h)'$ and contribute zero. At $t_0$, the Cartier
operator satisfies $\mathcal C\eta=A\eta$ and
$\mathcal C(x\eta)=B\eta$ by writing $1/y=f^h/y^p$ and extracting
the exponent $p-1$.

Here is the character calculation. On $s^7+q^7=1$ put $a=s^7$,
$u=s^3/q$, $v=-sq^2$ and
\[
 X=-u-1-v/u-1/v,\quad
 Y=-\frac{(uv+u+v)(u+v+1)}{uv}-5X/2.
\]
Choose $b_0^2=21$, and set $x=4X/21,\ y=8Y/b_0^3$.
Substitution gives $u^3v+u+v^3=0$ and
$Y^2=X^3+21X^2/4+7X$, giving the required cubic.
Put $D_{i,j}=s^i q^j\,da/(a(1-a))$,
$\Omega=D_{1,2}-D_{2,4}+D_{4,1}$ and
$\Psi=D_{5,3}+D_{3,-1}+D_{-1,5}$. The pullbacks are
\[
 \eta=b_0\Omega/7,\qquad x\eta=4b_0(\Psi-2\Omega)/147.
\]
Indeed $7a(1-a)d/da$ acts on $u,v$ by the factors
$3q^7+s^7,q^7-2s^7$. Acting on $X$ gives
$2Y(sq^2-s^2q^4+s^4q)$, and multiplication gives
$(X+2)\Omega=\Psi$. The pullback is nonzero by the distinct
characters for independent seventh-root actions, hence separable.

For $1\le i,j\le6$, take $\alpha,\beta\in\{1,\ldots,6\}$ with
$p(\alpha,\beta)\equiv(i,j)\bmod 7$ and set
$I=(p\alpha-i)/7$, $J'=(p\beta-j)/7$. Then
\[
 \mathcal C D_{i,j}=\binom{I+J'}I D_{\alpha,\beta}.
\]
Indeed remove $(s^\alpha q^\beta)^p$ and take partial fractions
of $da/(a^{I+1}(1-a)^{J'+1})$. Both pole orders are below $p$,
so only the two simple residues survive, with coefficient
$\binom{I+J'}I$ at zero. For $\Omega$ the output pairs are
$(6,5),(5,3),(3,6)$ in some order. Each has $I+J'\ge p$,
so $A(t_0)=0$. In $\Psi$ it suffices to read the output character
of $(5,3)$, distinct from the other two since Cartier divides
characters by $p$ modulo seven. For $r=3,5,6$ the corresponding
$(\alpha,\beta;I,J')$ are
\[
 (4,1;4m+1,m),\quad (1,2;m,2m+1),\quad (2,4;2m+1,4m+3).
\]
Comparison in $\mathcal C(x\eta)=B\eta$ gives
$B=(4/21)\left(\frac{21}p\right)\delta_r\binom{I+J'}I$ with
$\delta_3=\delta_5=1,\ \delta_6=-1$, using
$b_0^{1/p}/b_0=\left(\frac{21}p\right)$.
The three Cartier coefficients after reflection are
$\binom{3m+1}m$, $\binom{3m+1}m$, $\binom{3m+2}{m+1}$
in the order $r=3,5,6$. Their ratios to $\binom{3m}m$
are $(3m+1)/(2m+1)$ twice and
$(3m+2)(3m+1)/((m+1)(2m+1))$ once.
In the first and third cases reflection uses
$\binom{p-1-a}b\equiv(-1)^b\binom{a+b}b\bmod p$.
For $r=3$ use $a=2m+1,b=m$ with $m$ even. For $r=6$ use
$a=m+1,b=2m+1$, cancelling $\delta_6$.
Substitution of $m\equiv-r/7$ gives precisely $c_r$.
Since $\left(\frac{21}p\right)=
\left(\frac p3\right)\left(\frac p7\right)$ this proves
\[
 A_4(t_0)\equiv0,\qquad
 t_0(1-t_0)A_4'(t_0)\equiv-\frac2{21}\left(\frac p3\right)L\pmod p .
\]

The coefficientwise identity
$P_4(4t(1-t))\equiv A_4(t)^2\bmod p$ was proved in \S\ref{sec:transport}. Apply
$(Z\,d/dZ)^2$ using $Z\,d/dZ=t(1-t)(1-2t)^{-1}d/dt$.
At $t_0$ all terms containing $A_4(t_0)$ vanish, leaving
\[
 \left.(Z\,d/dZ)^2P_4\right|_{Z_0}
 \equiv2\frac{4L^2}{21^2}\frac{63^2}{65^2}
 =\frac{72L^2}{65^2}\pmod p.
\]
To compare this moment with $R$, use the same quartic marking at
$t_0$. The short coefficients give
$(P,Q,k)=(-5/63,-2/189,1/21)$ and
$(\ell,m)=(-4/65,-3/130)$. Because $t_0$ is rational the twist
making the mixed eigenvalue $p$ is now $-1$.
The computation of \eqref{marked} therefore gives
$-2m^2\vartheta=-9\vartheta/(2\cdot65^2)$ for the untwisted
second moment modulo $p$, as $S,K$ vanish there modulo $p$.
By \eqref{R} this equals $-504R/65^2$.
Cancellation gives the result.
At $p=13$ the direct values $R=115436277$ and $L=-44\cdot3/5$
give $R\equiv8\equiv-L^2/7\bmod13$. Now use \eqref{R}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{A}]
At the three bases the values of $2(\ell^2-G_0)/a$ are
$176$, $9/2$, $800/9$, respectively. For example at $1$,
$G_0=-4/63$ and $1764(16/441+4/63)=176$.
At $4096$ and $81$ the values of $G_0$ are $1/1008$ and
$-12/175$. Formula \eqref{S} and Lemma~\ref{lemma:septic}
give the three entries. At $p=5$ substitution of
$B_k=1,2,6,20,70$ and $(4k)!/(k!)^4=1,24,2520,369600,63063000$
for $0\le k\le4$ yields $(100,75,0)$ modulo $125$, as required.
\end{proof}

For $r=3,5,6$, the three alternative denominators in
\cite[Conjecture 4.8(ii)]{SunD} are the squares of
\[
 \binom{\lfloor3p/7\rfloor}m,\quad
 \binom{\lfloor6p/7\rfloor}{\lfloor2p/7\rfloor},\quad
 \binom{\lfloor3p/7\rfloor}{m+1},
\]
respectively. For the middle one use
$\binom{6m+4}{2m+1}\equiv-\binom{3m+1}{2m+1}\bmod p$
by reflecting all factors in the numerator. Thus each square
is $L^2$ modulo $p$ by the ratios in Lemma~\ref{lemma:septic}.
The two cube entries have ratio $352/9$ after removal of $p^2$.
For the split evaluation in \cite[Theorem 1.1]{SY} the terms
with $h<k<p$ vanish modulo $p^3$ since $p\mid B_k$.

\section{The offset derivative}\label{sec:harmonic}
\begin{proof}[Proof of Theorem \ref{B}]
Take $b=1$, $p>7$. The factorial identity in
\cite[\S13]{Block} expresses $\Phi_k(x)$ as
\[
 \Phi_0(x)B_k^3
 \frac{\prod_{j=1}^{2k}(1+2px/j)^3}
      {\prod_{j=1}^k(1+px/j)^6}.
\]
As $\Phi_0(0)=1$ and $\Phi_0'(0)=0$ by that same identity,
the linear coefficient is $6pB_k^3(H_{2k}-H_k)$, even when
$2k\ge p$. The latter terms are divisible by $p^3$, because
$B_k^3$ contributes three factors and the harmonic difference
loses at most one. Lemma~\ref{lemma:col} and the middle
component of the first equation in \eqref{marked} now give
\[
 6p\HH_p\equiv-\frac{p^2}{U}(2\ell+G_1)
 =\frac{784p^2}{\vartheta}\pmod{p^3}.
\]
Here $2\ell+G_1=-8/9$. Division by $6p$ followed by
Lemma~\ref{lemma:septic} proves the formula. At $5$ the two
nonzero terms are $4$ and $126$, giving $130\equiv5\bmod25$,
in agreement with $L=8/3$. The coefficient of $p$ is a unit
throughout the stated range.
\end{proof}

\section{The reciprocal comparison}\label{sec:V}
Define
\[
 C_b=\sum_{k=0}^{h_b}\frac{s_k(b)}{k+1},\qquad
 D_b^\ast=\sum_{k<p}\frac{s_k(b)}{(k+1)^2},
 \qquad h_b=\begin{cases}h&d=2,\\p-1&d=4.\end{cases}
\]
Dropping the last term has different effects in these two sums.

\begin{lemma}[Reciprocal reductions]\label{lemma:rec}
Let $p>3$ be prime. Omit the base subscript in this lemma.
Then modulo $p^3$ one has
\begin{align}
 C&\equiv 2S+K/c-2(1-z)T/(cz)-[d=4]p^2,\label{Ceq}\\
 V_1&\equiv -4(1-z)T+(4z-2)K+(4zc-1)S.\label{Veq}
\end{align}
Here $[d=4]$ equals one for $d=4$ and zero otherwise.
For $d=2$ at the same precision,
\begin{align}
 V_2&\equiv (2z-2)K+(z-2)S-3V_1,\label{V2}\\
 V_3&\equiv (z-1)S-3V_1-3V_2.\label{V3}
\end{align}
For both signatures,
\begin{equation}\label{Deq}
 D^\ast\equiv2(1-1/z)K/c-S/c+(2+1/c)C-\psi p\pmod{p^2}.
\end{equation}
\end{lemma}
\begin{proof}
Prime a sum to indicate the range $0\le k\le p-2$.
By Wilson's theorem $B_{p-1}/p\equiv-1\bmod p$.
For the quartic remove multiples of $p$ from $(4p-4)!$,
giving $(4p-4)!/p^3\equiv 6(-1)^3(p-4)!\equiv -1\bmod p$.
Thus $s_{p-1}/p^3\equiv-\psi\bmod p$.
Since the cube terms from $h+1$ through $p-2$ vanish modulo $p^3$
even after division by $k+1$, we have
$C\equiv C'-[d=4]p^2\bmod p^3$ and
$D^\ast\equiv (D^\ast)'-\psi p\bmod p^2$.

The finite difference used in \cite[Lemma 6.2]{Block} starts from
\[
 (k+1)^3s_{k+1}=z(k+1/2)(k^2+k+c)s_k .
\]
Divide by $k+1$, $(k+1)^2$ and $2k+1$ in turn. Summation over
$0\le k\le p-2$ gives the exact rational identities
\begin{align*}
 T&=z(T'+K'/2+cS'-cC'/2),\\
 K&=z(K'-S'/2+(c+1/2)C'-c(D^\ast)'/2),\\
 4T+2K+S+V_1&=4z(T'+K'+cS').
\end{align*}
For the last formula use
$8k^3/(2k-1)=4k^2+2k+1+1/(2k-1)$, which vanishes at zero.
Removing primes on polynomial moments costs a multiple of $p^3$.
Solving the three equations gives \eqref{Ceq}, \eqref{Deq}
and \eqref{Veq}. At a cube base rewrite the recurrence as
$(2k)^3s_k=z(2k-1)^3s_{k-1}$.
Divide by $(2k-1)^2$ and $(2k-1)^3$ before expanding
$(2k)^3=((2k-1)+1)^3$. The left sides sum to
$2K+2S+3V_1+V_2$ and $S+3V_1+3V_2+V_3$,
the right sides to $z(2K'+S')$ and $zS'$. This proves the last
two cube reductions.
\end{proof}

\begin{proof}[Proof of Corollary \ref{C}]
For inert $p>7$ insert \eqref{S}--\eqref{T} into \eqref{Veq}.
The coefficients of $S_b,p,U$ in this substitution, with
$A=2\ell^2+2G_1\ell+2G_0$ and $D=4\ell^2+2G_1\ell$, are
\[
 -4(1-z)A+2\ell(4z-2)+4zc-1,\quad
 4(1-z)D-2\ell(4z-2),\quad -4(1-z).
\]
With $U=\vartheta/882$ the resulting expressions are
\begin{align*}
 V_{1,1}&\equiv 1584p^2/(7\vartheta)+80p/7+2\vartheta/7,\\
 V_{4096,1}&\equiv -99p^2/(28\vartheta)-5p/28-\vartheta/224
 \pmod{p^3}.
\end{align*}
All three coefficients cancel after multiplication of the second
line by $64$. For $p=3,5$ direct evaluation gives the pairs
$(25,11)$ modulo $27$ and $(54,89)$ modulo $125$, respectively.
In both cases the linear combination is zero.
\end{proof}

\section{Additional reciprocal evaluations}\label{sec:other}
Here we give the remaining entries of \cite[Conjectures
5.20--5.22]{SunA}. For inert primes $p>7$ insert
$S_b=0$, $K_b=-2\ell p$, $T_b=-(4\ell^2+2G_1\ell)p+a(112R+128p)$
modulo $p^2$ from Lemma~\ref{lemma:row} and \eqref{R} into
Lemma~\ref{lemma:rec}. This gives, modulo $p^2$,
\[
\begin{array}{c|ccc}
 b&C_b&D_b^\ast&V_{b,1}\\\hline
 1&R&6R+2p&32R+48p\\
 4096&-64R-66p&-384R-(456+e)p&-R/2-3p/4\\
 81&3R/2+4p/3&11R+94p/9&16R/9+208p/81
\end{array}
\]
For instance, the $4096$ entry of $D_b^\ast$ is
$-504(5p/42)+6(-64R-66p)-ep$.
Equations \eqref{V2} and \eqref{V3} then give
\begin{align*}
 (V_{1,2},V_{1,3})&\equiv (-96R-96p,192R+144p),\\
 (V_{4096,2},V_{4096,3})&\equiv
 (3R/2+129p/64,-3R-243p/64)\pmod{p^2}.
\end{align*}
For the first sum in \cite[Conjecture 5.20]{SunA},
$\binom{\lfloor3p/7\rfloor}m$ is respectively
$L,L/4,L/2$ modulo $p$ up to sign, by taking ratios as in
Lemma~\ref{lemma:septic}. The small cases below include $p=3$.

For $p=x^2+7y^2>7$ put $Y=y^2$, $P_2=p^2/Y$.
Theorems 1.1 and 1.8 of \cite{SY} and the split mixed row
$M\psi\FC=pM$ just proved give at every one of the three bases
\[
 S_b\equiv4x^2-2p-\frac{p^2}{4x^2}
 \equiv2p-28Y+P_2/28,\qquad K_b\equiv2\ell(S_b-p)\pmod{p^3}.
\]
Here $x,y$ are nonzero modulo $p$. To find the second moment observe that $\psi\FC$
acts on $E,M,J$ diagonally with entries $X,p,p^2/X$ because the
square of the mixed eigenvalue is the product of the other two.
Thus $X\equiv S_b\bmod p^3$ and the last row gives
\[
 T_b\equiv(2\ell+G_1)K_b-2(\ell^2-G_0)(S_b-p^2/S_b).
\]
Eliminating $\ell$ via $K_b=2\ell(S_b-p)$ gives the equivalent
Gram relation
\[
 2(1-z)S_bT_b\equiv
 (1-z)K_b^2+zS_bK_b+cz(S_b^2-p^2)\pmod{p^3}.
\]
Since $S_b$ is a unit, divide by $S_b$ and replace
$K_b^2/S_b$ by $4\ell^2(S_b-2p-P_2/28)$.
Putting the resulting $T_b$ in Lemma~\ref{lemma:rec} gives
\[
\begin{array}{c|ccc}
 b&C_b&D_b^\ast&V_{b,1}\\\hline
 1&-44Y+2p&-68Y&-36Y+14p-7P_2/4\\
 4096&72Y+2p&-1136Y+(64-e)p&22Y-7p/4-7P_2/256\\
 81&-100Y/3+2p-p^2&-436Y/9+4p/3&436Y/27-50p/81-23P_2/324
\end{array}
\]
Here $C_b,V_{b,1}$ are read modulo $p^3$ and $D_b^\ast$
modulo $p^2$. The remaining cube sums modulo $p^3$ are
\begin{align*}
 V_{1,2}&\equiv-284Y+34p+23P_2/4,\\
 V_{1,3}&\equiv-804Y-18p-39P_2/4,\\
 V_{4096,2}&\equiv-17Y+97p/64+5P_2/256,\\
 V_{4096,3}&\equiv201Y/16-81p/64-3P_2/256.
\end{align*}

At the remaining admissible primes the entries, reduced modulo
$p^2$ after cancellation, are
\[
\begin{array}{cc|rrrrr}
 p&b&C_b&D_b^\ast&V_{b,1}&V_{b,2}&V_{b,3}\\\hline
 3&1&5&0&7&6&6\\
 3&4096&4&0&2&3&3\\
 5&1&2&22&4&3&4\\
 5&4096&17&22&14&8&9\\
 5&81&18&2&13&-&-
\end{array}
\]
These follow by substituting the first three or five terms listed
in the proof of Theorem~\ref{A}. In particular $R=5,77$ at
$3,5$ respectively, in agreement with $-L^2/7$ modulo $p$.
This completes the deductions for the three journal statements.

\section{A finite pairing for cubic periods}\label{finiteIV}
Here $p>3$, $h=(p-1)/2$ and $\theta=z\,d/dz$. Put
\[
 F_X=\sum_{k=0}^{h}\frac{(1/2+X)_k^3}{(1+X)_k^3}z^k,\qquad
 S=F_0,\quad K=\theta S,\quad T=\theta^2S,\quad
 J=\left.\partial_X F_X\right|_{X=0}.
\]
Here $(a)_k=\prod_{j=0}^{k-1}(a+j)$. All expansions at $X=0$ are integral. At $z=64/b$, $S=P_b$, $J=6A_b$, since $\sum_{i=1}^k((i-1/2)^{-1}-1/i)=2(H_{2k}-H_k)$.

\begin{lemma}[Finite pairing]\label{gramIV}
Put $D=\theta+X$, $Y=F_X$ and
\[
 Q_X=-zY^2/4-zYDY+(1-z)(2YD^2Y-(DY)^2).
\]
Then, coefficientwise in $z$,
\[
 Q_0\equiv-p^2 z^p/4\pmod{p^3},\qquad
 (\partial_XQ_X)_{X=0}\equiv-p z^p\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
The adjacent coefficient ratio gives the exact defect
\[
 (D^3-z(D+1/2)^3)Y=X^3-R(X)z^{h+1},\quad
 R(X)=(p/2+X)^3\frac{(1/2+X)_h^3}{(1+X)_h^3}.
\]
The rule $(\theta+2X)(uv)=(Du)v+uDv$ gives
\[
 (\theta+2X)Q_X=2Y\big(X^3-R(X)z^{h+1}\big).
\]
Indeed the terms in $(DY)^2$ and $(DY)D^2Y$ cancel and the remaining operator after extracting $2Y$ is $(1-z)D^3-3zD^2/2-3zD/4-z/8$.
Write $c(X)=[z^h]Y$, so $c(0)\equiv(-1)^h\bmod p$. The constant coefficient of $Q_X$ is $X^2$. For $1\le j<p$, division by $j+2X$ leaves orders at least three and two in $p$ at coefficients $X^0,X^1$. The highest degree is $2h+1=p$, with exact coefficient
\[
 -\frac{2R(X)c(X)}{p+2X}=-(p/2+X)^2 c(X)^2.
\]
Its first two coefficients give exactly the claims.
\end{proof}

\begin{lemma}[Wronskian]\label{wIV}
There is a polynomial identity
\[
 S(S+\theta J)-KJ\equiv S(1-z)^h\pmod p .
\]
At $z\in\Zp$ with $z(1-z)T$ a unit and $S\equiv K\equiv0\bmod p$, put $\kappa=K/p\bmod p$ and $\chi=-(1-z)^h\bmod p$. Then $p^2\mid S$, $p\mid J$ and
\[
 \frac{S}{p^2}\equiv\frac{\kappa^2-z/(4(1-z))}{2T},
\qquad
 \frac{J}{p}\equiv\frac{\chi\kappa-z/(2(1-z))}{T}\pmod p .
\]
\end{lemma}
\begin{proof}
Over $\mathbb Q$ allow all $k\ge0$ and denote these series by a subscript $\infty$. The defect now equals $X^3$. Applying the operator to $z^XF_{X,\infty}$ and differentiating shows that $S_\infty$ and $U=J_\infty+S_\infty\log z$ solve
$\theta^3y=z(\theta+1/2)^3y$. This equation is the symmetric square of $\theta^2f=z(\theta+1/4)^2f$. Indeed, putting $a=z/(2(1-z)),\,c=z/(16(1-z))$, each product $y$ of two solutions of $\theta^2 f=a\theta f+cf$ satisfies
\[
 \theta^3y=3a\theta^2 y+(\theta a+4c-2a^2)\theta y+(2\theta c-4ac)y,
\]
by the product rule. Substitution gives the asserted operator.

Choose the regular solution $f(0)=1$, and take $g=f\int(1-z)^{-1/2}f^{-2}\,dz/z$ with zero constant of integration. Then $f\theta g-g\theta f=(1-z)^{-1/2}$, whose logarithmic derivative is $a$, proving the equation for $g$. Matching the regular solution by its constant term gives $S_\infty=f^2$. Subtracting $fg$ from $U$ cancels the logarithm and leaves a regular solution of constant zero, hence $U=fg$. Consequently
\[
 S_\infty\theta U-U\theta S_\infty=f^2(1-z)^{-1/2}.
\]
For $h<k<p$ the triple factor in the numerator makes both the coefficient and its derivative vanish modulo $p$. Through degree $p-1$ the last factor on the right reduces to $(1-z)^h$ by binomial expansion. The resulting polynomials on both sides have degree at most $2h=p-1$, proving the identity.

At the specified root the first pairing of Lemma~\ref{gramIV} modulo $p^2$ gives $2(1-z)ST\equiv0$, hence $p^2\mid S$. Applying $\theta$ to the polynomial identity gives $-TJ\equiv0$. Applying $\theta$ once more gives $-T\theta J\equiv T(1-z)^h$, hence $\theta J\equiv\chi$. Divide the two pairings by $p^2$ and $p$, respectively. Since $(DY)'_X|_{0}=S+\theta J$ and $z^p\equiv z$, the equations become
\[
 (1-z)(2TS/p^2-\kappa^2)\equiv-z/4,\quad
 (1-z)(2TJ/p-2\chi\kappa)\equiv-z\pmod p.
\]
Solving proves the lemma.
\end{proof}

\subsection{Four regular inert evaluations}
Use $p\equiv2\bmod3$ in the first two rows and $p\equiv3\bmod4$ in the last two. The entries are in $\Fp$.
\[
\begin{array}{r|rrrrrr}
 b& z&\chi&\kappa&T&P_b/p^2&A_b/p\\\hline
16&4&1&1/3&-2B^2/9&-1/B^2&-3/(4B^2)\\
256&1/4&e&e/6&-2eB^2/9&e/(8B^2)&0\\
-8&-8&-1&-1/3&2C^2/9&3/(4C^2)&7/(12C^2)\\
-512&-1/8&-t&-t/6&2tC^2/9&t/(8C^2)&t/(6C^2)
\end{array}
\]
We justify each input. With $z=4w(1-w)$ one has
\[
 S(z)\equiv \mathcal P(w)^2,\qquad
 \mathcal P(w)=\sum_{k=0}^h\binom hk^2w^k
 =e[X^{2h}]\big(X(X-1)(X-w)\big)^h .
\]
The last equality follows by expansion. For the first, substitute $z=4w(1-w)$ into the equation for $f$. By the chain rule the result for $v(w)=f(z)$ is
$w(1-w)v''+(1-2w)v'-v/4=0$. Thus $v$ has coefficients $(1/2)_k^2/k!^2$. Through degree $p-1$ both $S_\infty$ and $v$ reduce to their truncations at $h$, and both sides after substitution have degree at most $p-1$. This proves the first identity, also a case of \cite[Lemma~5.1]{Digit}.

For $z=4$ choose $w(1-w)=1$ over $\overline{\mathbb F}_p$. Translate the monic cubic to $X^3+aX+q$, with
\[
 a=(w-w^2-1)/3,\qquad q=w(1+w)/3-2(1+w)^3/27 .
\]
Translation preserves the displayed coefficient modulo $p$ since $\binom{j}{p-1}$ vanishes for $p\le j\le 3h$. Now $a=0$, $q^2=-1/27$. At $p=6m+5$, $2h=6m+4$ is absent from powers of $X^3+q$. Differentiating before evaluation, the derivative in $q$ vanishes for the same reason. The derivative in $a$ gives
\[
 \mathcal P'(w)=e\,h(1-2w)\binom{3m+1}m q^m/3 .
\]
Since $\theta w=1/(1-2w)$ here, $S=K=0$ modulo $p$ and $T=2h^2\binom{3m+1}m^2q^{2m}/9$. Euler's criterion gives $q^{2m}=(-3)^{-3m}=-9$ and $\binom{3m+1}m/B=(2m+2)/(3m+2)=-2/3$ in $\Fp$, proving the first value of $T$.

At $p=4m+3$, $w=-1$, the coefficient $[X^h](X^2-1)^h$ is zero. Its parameter derivative, including $e$, gives
\[
 \mathcal P'(-1)=h[X^h](X-1)(X^2-1)^{2m}=h(-1)^m C .
\]
Since $\theta w=-2/3$, squaring yields $T=2C^2/9$. Modulo $p$ the coefficient of $z^k$ in $S$ is $(-1)^k\binom hk^3$, hence $S(z)=(-z)^hS(1/z)$. Differentiating twice at a double root gives $T(z)=(-z)^hT(1/z)$. This supplies the other two roots and second moments.

Quadratic reciprocity gives the signs $\chi$. In the order $b=16,-8$ we have $3K+S\equiv p,ep\bmod p^2$ by \cite[(1), (3)]{GZ}. In the order $256,-512$ we have $6K+S\equiv ep,etp\bmod p^2$ by \cite[Theorems~3--4]{Long} and \cite[Theorem~1.3]{Swisher}, as recorded in \cite[Remark~22(b)]{SunW}. Since $p^2\mid S$ by Lemma~\ref{wIV}, these determine $\kappa$. Its two formulas, with $J=6A_b$, give the last two columns. For example at $16$ one obtains $J/p=(1/3+2/3)/T$. At $-8$ the result for $P_b$ recovers \cite[Theorem~3.5(i)]{S26} since $\binom{2m+1}m/C=(2m+1)/(m+1)\equiv-2\bmod p$.

\subsection{Singular and split periods}
\begin{proof}[Completion of Theorem~\ref{D}]
For $p>7$ let $G=\Gamma_p(1/4)^4$, where $\Gamma_p$ is the continuous extension of $(-1)^n\prod_{1\le j<n,\,p\nmid j}j$, and let $q=(2^{p-1}-1)/p$. Long and Ramakrishna \cite[Theorems~3 and 29]{LR} give $P_{64}\equiv-G$ at split primes and $P_{64}\equiv-p^2G/16$ at inert primes modulo $p^3$, and $P_{-512}\equiv-tG$ at split primes. For $p=4m+3$, $1/4\equiv m+1\bmod p$. Therefore $G\equiv(m!)^4=4/C^2\bmod p$ by Wilson's identity $(h!)^2\equiv1$ and $h=2m+1\equiv-1/2\bmod p$. This gives the singular inert value.

For the split rows at $16,256,-8$ use \cite[Theorems~1.2 and 1.3]{SY}. The split normalization at $64,-512$ is given by \cite[Theorem~1.18]{Beukers}, see also \cite[(3.15)]{S26} for $-512$. In particular the unit root $\alpha$ with trace $2u$ and norm $p$ satisfies $\alpha=2u-p/\alpha$, whence $\alpha^2\equiv4u^2-2p-p^2/(4u^2)\bmod p^3$. The regular inert rows were proved above. At the remaining primes, direct substitution of $B_0,B_1,B_2,B_3=1,2,6,20$ gives the following pairs $(P_b\bmod p^3,A_b\bmod p^2)$, also used below.
\[
\begin{array}{c|ccccc}
p&-8&64&-512&16&256\\\hline
3&(0,4)&(18,4)&(9,4)&-&-\\
5&(19,21)&(19,17)&(106,12)&(100,15)&(50,0)\\
7&(245,0)&(147,14)&(98,35)&(149,26)&(194,46)
\end{array}
\]
This covers all assertions, with $C=1$ at $p=3$.
\end{proof}

\section{Split harmonic derivatives}\label{splitIV}
\begin{proof}[Proof of Corollary~\ref{E}]
Take $p>7$ and keep $q,G$ as above. Subtracting half the first harmonic evaluation in \cite[(23), (26)]{Tauraso} from the second gives
\[
 A_{64}\equiv\begin{cases}
 -G(q-pq^2/2)&p\equiv1\bmod4,\\
 -pG/24&p\equiv3\bmod4
 \end{cases}\pmod{p^2}.
\]
For $p\equiv3\bmod4$ the singular calculation gives $A_{64}\equiv-p/(6C^2)$, hence both comparisons follow from the inert table. That table already gives $A_{256}\equiv0$ in the inert class modulo three.

For the remaining rows apply \S\ref{sec:transport} with
$d=2$, $w=1/b$, $z=64w$, and $\psi=1$. These four parameters are
$4,1/4,-8,-1/8$, all regular for $p>7$. Write $M=\FC$ for the
closed matrix in this paragraph. The comparison just proved
identifies it with $p^2$ times the inverse symmetric square of
crystalline pullback.

For $z=4,-8$ the corresponding curves have $j=0,1728$ respectively by $j=64(4-z)^3/z^2$. They admit a primitive third or fourth root acting on the differential. The reciprocal parameters have $j=54000,287496$. To see the isogenies translate $y^2=x^3+1$ at $-1$ and $y^2=x^3-x$ at $1$ respectively to $y^2=x(x^2+ax+c)$ with $(a,c)=(-3,3),(3,2)$. Quotient by $(0,0)$ as in \cite[Lemma~3.3]{Block}. The new pair is $(-2a,a^2-4c)$, and insertion in $256(a^2-3c)^3/(c^2(a^2-4c))$ gives the claimed invariants. All discriminants are units for $p>7$. Equal invariants permit identification over an unramified extension since the scale has unit twelfth power and $p\nmid12$. Composing the automorphism with the dual isogeny and the isogeny multiplies the differential eigenvalues by two. In each split class arithmetic Frobenius fixes the two eigenvalues, which are distinct. Naturality thus preserves the holomorphic eigenline. Its square is the first coordinate row under the stated comparison, so $M_{01}=0$.

Write $\lambda=\log(w^{p-1})$. The derivative calculation of \S\ref{sec:harmonic} with weight $w^k$ gives $F_{01}\equiv6p A_b\bmod p^3$. In the logarithmic variable the column of index one of $P(w^p,w)$ is
$(\lambda+O(p^3),1+O(p^2),O(p))^t$. Indeed the initial values of the first coordinate and its first two logarithmic derivatives are $0,1,0$. The same factorial bound as in Lemma~\ref{lemma:col} controls higher terms. Since $F_{02}\in p^2\Zp$ and $F_{00}\equiv P_b\bmod p^3$, we obtain
\[
 0=M_{01}\equiv6p A_b+\lambda P_b\pmod{p^3}.
\]
For $|b|=2^j$ this gives $A_b\equiv jP_b(q-pq^2/2)/6\bmod p^2$. The exponents $3,9$ and $4,8$ together with Theorem~\ref{D} give the split equations. The comparison of $64,-512$ here is already in \cite[Theorem~1.1 and Remark~1.2]{Mao}. At $3,5,7$ the displayed pairs give the equations without division by three.
\end{proof}

\section{Examples, scope and reproducibility}
\subsection{Two versions of the cubic denominator}
At $p=11=2^2+7\cdot1^2$, $V_{4096,3}\equiv27\bmod121$,
whereas $201/16+81/64$ in \cite[Conjecture 2.21]{SunC}
gives $80$. The journal expression gives $27$. At $5$ the earlier
$3R/2-3p/64$ for $V_{4096,2}$ gives $18$ modulo $25$ against
the actual $8$. The two coefficients in \cite{SunA} address both
discrepancies. The earlier full sums with denominator $k+1$
at cube bases differ from the half sums by a multiple of $p^2$,
as verified in the proof of Lemma~\ref{lemma:rec}. Thus reduction
gives \cite[Conjectures 2.20 and 2.22]{SunC} as printed.

\subsection{Limitations and open problems}
The discriminant-seven calculation uses the marked crystalline comparison and
digit-transfer estimates specified in \S\ref{sec:transport}.
The construction requires a regular parameter and a smooth model, so the singular case is treated separately.
For the different bases of \cite[Conjecture 54(i)]{SunW},
Mao \cite[Theorem 1.1 and Remark 1.2]{Mao} combines Tauraso's
evaluations with his own to compare $64$ and $-512$ at
$p\equiv1\bmod4$. The formula for $\HH_p$ concerns only part (iii). A fourth digit would require controlling the
remainder of the cubic coefficient in Lemma~\ref{lemma:col}.

\subsection{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The accompanying script \texttt{check\_00907.py} uses the Python
standard library. Run \texttt{python -B check\_00907.py 211}.
The test uses integer factorials and exact rational arithmetic,
then inverts the reduced denominator modulo the requested prime
power. This covers the scalar, period, reciprocal and harmonic
formulas, including the excluded small primes by direct evaluation.
With Python 3.12.16 on a CPU the full script, which includes
additional companion bases, checked 1,311 congruences at 46 odd primes
through 211. It checked the exact valuation in Theorem~\ref{B}
at all 22 eligible primes in this range. These tests supplement the
proofs. No formal verification is claimed.

For Theorem~\ref{D} and Corollary~\ref{E} run \texttt{python -B check\_harmonic54.py}. This checks the harmonic comparisons through $211$ directly. The additional \texttt{dualcheck83.cu} kernel computes the periods, their first two moments and two harmonic moments at seven bases. The driver \texttt{dualcheck83.py} checks the pairings and inert formulas over 5,131 primes from $5$ through $49,999$ with a direct CPU comparison through $251$. The accompanying receipts record these bounds. The crystalline comparison is proved analytically in Section~\ref{sec:transport}.

\paragraph{Independent finite check.}
The accompanying \href{https://github.com/sapinedamo/supercongruences-atlas/tree/main/tools/period_jets}{CUDA and Python programs} check the first three moments at bases $1$ and $4096$ and their quadratic identity.
Compile \path{jets84.cu} with NVCC and run
\path{python jets84.py --portable ./jets84} with assertions enabled.
The recorded run used an RTX 3050 Laptop GPU, with the PrimeLabCUDA
2.0.0 sieve checked by trial division. It covered the $5{,}131$
primes from 5 through $49{,}999$. Direct integer binomial sums
independently checked the output through 251. The common receipt
\path{jets84.json} records the ranges, counts and SHA-256 checksum.
These finite tests do not prove the comparison or any uniform claim.

\subsection{Provenance statement}
OpenAI ChatGPT and Codex assisted in deriving the formulas,
checking finite cases, comparing source statements and drafting
the text. Human review of the mathematical arguments and attribution
is pending.

\end{document}